\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Exponential observable memory decay at finite Hankel rank and the Rényi threshold},
  pdfauthor={requirebuzz},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Exponential observable memory decay at finite Hankel rank and the
Rényi threshold}
\author{requirebuzz}
\date{}

\begin{document}
\maketitle
\begin{abstract}
For any stationary process of finite Hankel rank, the past and future
become conditionally independent given a separating observation block at
an exponential rate in total variation and in Rényi divergence of every
fixed order strictly between zero and two. The order-two
likelihood-ratio moment is bounded by the Hankel rank, and at order two
exponential decay can fail even for a binary stationary one-dependent
process of rank two. No ergodicity or finite marginal entropy is needed.
\end{abstract}

\subsection{Finite-rank hypothesis and observable
memory}\label{finite-rank-hypothesis-and-observable-memory}

Let \((X_i)_{i\in\mathbb Z}\) be any stationary process on a standard
Borel space. Index a Hankel matrix by pairs of finite measurable
rectangle events \(u,v\), including the empty rectangle. Its entries are
the probabilities \(p(uv)\) of concatenations on successive sites.
Suppose its real rank is \(r<\infty\). This includes any stationary
finite-state hidden Markov output and any stationary sequence of
classical outcomes of a fixed quantum instrument on a finite-dimensional
memory. In each case word probabilities have a finite linear
representation, on hidden-state rows or on Hermitian matrices
respectively.

Take \(U=X_{-\infty:0}\), \(W=X_{1:n}\) and \(Z=X_{n+1:\infty}\). Let
\(P_n\) be their joint law and let \(Q_n\) be the law obtained by
drawing \(W\) with its original distribution and drawing the two sides
independently given \(W\), each with its original conditional law. We
use the ordinary Rényi divergence of these two laws. At order one this
is conditional mutual information.

\subsubsection{Main theorem}\label{main-theorem}

For constants depending on the process there is \(0<\rho<1\) such that

\[
\|P_n-Q_n\|_{\mathrm{TV}}\le C\rho^n,\qquad
\int\left(\frac{dP_n}{dQ_n}\right)^2dQ_n\le r.
\]

For every fixed \(0<\alpha<2\) there are \(C_\alpha<\infty\) and
\(0<\rho_\alpha<1\) with

\[
D_\alpha(P_n\|Q_n)\le C_\alpha\rho_\alpha^n.
\]

All statements apply uniformly to shorter exterior blocks by projection.
No ergodicity or finite marginal entropy is required. For a discrete
process with \(H(X_0)<\infty\) and entropy rate \(h\) we obtain

\[
0\le H(X_{n+1}\mid X_{1:n})-h\le C_1\rho_1^n,
\]

by stationarity, the conditional entropy formula for the entropy rate,
and data processing. For finite alphabets this also bounds the relative
entropy cost of approximating a length-\(N\) record by its order-\(n\)
Markov approximation with the correct initial law by
\((N-n)C_1\rho_1^n\) when \(N\ge n\), by the chain rule.

\subsubsection{Proof}\label{proof}

For completeness, on the span of functions \(v\mapsto p(uv)\), appending
a letter event \(B\) to \(u\) is a well-defined linear map. Any linear
relation persists by evaluating at \(Bv\). Choose row coordinates,
denote the empty row by \(\ell\), and let \(b\) be the column evaluating
at the empty event. Then \(p(w)=\ell M_w b\) for rectangle events. Here
\(M_w\) is the product of the appending maps, \(\ell b=1\), and the rows
\(\ell M_u\) and columns \(M_v b\) respectively span the row and column
spaces. Fix finite bases from both families.

For arbitrary measurable events \(E\) of length \(n\), define \(M_n(E)\)
by prescribing its pairings on these bases to be \(p(uEv)\). This
extends the rectangle definition and is a countably additive matrix
measure. Other rectangle pairings satisfy the same rule by uniqueness of
extension. Stationarity gives \(p(uEv)\le p(E)\), so with \(\mu_n\) the
law of \(W\) we have bounded densities

\[
 F_n(w)=\frac{dM_n}{d\mu_n}(w),\quad
 \|F_n(w)\|\le C,\quad \ell F_n(w)b=1
\]

almost surely, uniformly in \(n\). Multiplication of matrix measures on
successive blocks holds on rectangles and hence on the product sigma
field. In particular the density of \(M_{n+m}\) relative to
\(\mu_n\otimes\mu_m\) is \(F_n(w)F_m(z)\).

Set \(E_n(w)=F_n(w)-F_n(w)b\ell F_n(w)\). For a fixed past basis event
\(u\), let \(L_n=P(u\mid X_{1:n})\). If \(v\) is a future basis
rectangle of length \(m\) on the next \(m\) sites, its pairing is

\[
 \ell M_u E_n(W) M_v b
 =\mathbb E[(L_{n+m}-L_n)\mathbf 1_v\mid W].
\]

By bounded martingale convergence its \(L^1\) norm tends to zero.
Testing the two finite bases proves \(\mathbb E\|E_n(W)\|\to0\).

For \(r\ge2\) define

\[
 B_n=\int\|\textstyle\bigwedge^2 F_n(w)\|^{1/2}\,d\mu_n(w).
\]

For \(r=1\) take \(B_n=0\). The bounded matrices \(F_n\) approach rank
at most one in probability by the last paragraph, so \(B_n\to0\). The
integrand as a function of the matrix is positively homogeneous of
degree one. To compute \(B_{n+m}\) we may therefore use
\(\mu_n\otimes\mu_m\) as the dominating measure instead of
\(\mu_{n+m}\). Indeed \(\mu_{n+m}=\ell M_{n+m} b\) is dominated by the
product measure, and the chain rule for densities applies. Exterior
multiplication gives \(B_{n+m}\le B_n B_m\), hence exponential decay.
For a row \(x\) and column \(y\),

\[
 x E_n y =
 \det\begin{pmatrix}
  x F_n y & x F_n b\\
  \ell F_n y & \ell F_n b
 \end{pmatrix}.
\]

This bounds \(\|E_n\|\) by \(C'\|\bigwedge^2 F_n\|\), hence by
\(C''\|\bigwedge^2 F_n\|^{1/2}\) using uniform boundedness. Thus
\(\mathbb E\|E_n\|\) decays exponentially.

For finite exterior lengths \(a,c\), the joint law has density

\[
 \ell F_a(u) F_n(w) F_c(z)b
\]

relative to \(\mu_a\otimes\mu_n\otimes\mu_c\), by the matrix
multiplication rule. The conditional product has the same expression
with the middle matrix replaced by \(F_n(w)b\ell F_n(w)\). Thus the
total variation distance is bounded by a constant times
\(\mathbb E\|E_n\|\), uniformly in \(a,c\). Passage to increasing finite
windows gives the asserted bound for the two infinite sides.

For fixed \(w\) and any finite partitions of the two finite exterior
windows, the joint probability table conditional on \(w\) has rank at
most \(r\) by the same factorization. For a probability table \(D\) with
positive row and column marginals \(u,v\) (discarding zero rows and
columns), the matrix \(D_{ij}/\sqrt{u_iv_j}\) is a contraction by
Cauchy--Schwarz under the joint law. Its squared Frobenius norm, which
is the squared \(L^2\) norm of the likelihood ratio relative to the
product, is at most its rank, hence at most \(r\). Integrate over \(w\).
Along increasing finite partitions of exterior windows generating both
infinite exterior sigma fields, keeping the whole middle window
throughout, these likelihood ratios form a bounded \(L^2(Q_n)\)
martingale. Its limit is the density of \(P_n\) by uniqueness on the
generating fields, with the same bound.

Writing \(L=dP_n/dQ_n\), for \(1<\alpha<2\) we have

\[
 \mathbb E_{Q_n}|L-1|^\alpha
 \le (\mathbb E_{Q_n}|L-1|)^{2-\alpha}
      (\mathbb E_{Q_n}|L-1|^2)^{\alpha-1}.
\]

For \(x\ge0\), \(x^\alpha-1-\alpha(x-1)\le C_\alpha|x-1|^\alpha\), by
Taylor expansion near 1 and the power bound at infinity. Integration and
\(\log x\le x-1\) give exponential decay of \(D_\alpha\). For smaller
orders, including KL, use monotonicity in the order. \(\square\)

\subsubsection{Sharpness at order two for a binary one-dependent
process}\label{sharpness-at-order-two-for-a-binary-one-dependent-process}

Take iid Bernoulli variables \(B_i\) of bias \(0<p<1/2\), and
\(X_i=B_i\oplus B_{i+1}\). This is stationary and one-dependent, with
Hankel rank at most two from the two-state edge presentation. Its rank
is exactly two because the probabilities of adjacent ones are \(p(1-p)\)
jointly versus \(4p^2(1-p)^2\) under independence.

From \(U\) one recovers \(B_1\) almost surely. Indeed the two candidate
half-paths are complements, and exactly one has empirical frequency
\(p\) by the strong law. Likewise \(Z\) recovers \(B_{n+1}\). Given
\(W=w\), the boundary bits differ by a known parity. Each of the two
possible labels \(B_1=i\) has positive conditional mass \(q_i(w)\).
Given that label and \(w\), the two exterior halves are independent by
the iid construction. The likelihood ratio therefore equals \(1/q_i(w)\)
on the matching pair of classes, which has conditional product mass
\(q_i(w)^2\), and zero off these two classes. Consequently

\[
 \int (dP_n/dQ_n)^2\,dQ_n=2,\qquad
 D_2(P_n\|Q_n)=\log 2
\]

for all \(n\). The obstruction to a bound uniform over all finite
exterior lengths follows by taking those lengths to infinity, even
though the two infinite halves were used to compute it. The rank-two
example also rules out a rank-only uniform rate at order one. For fixed
\(n\), taking \(p\uparrow1/2\) sends the posterior label entropy to
\(\log 2\), which equals the limiting value of the conditional mutual
information along these biased models.

\subsection{Context and scope}\label{context-and-scope}

N. F. Travers, \emph{Exponential Bounds for Convergence of Entropy Rate
Approximations in Hidden Markov Models Satisfying a Path-Mergeability
Condition}, \href{https://arxiv.org/abs/1211.6181}{arXiv:1211.6181},
gives an entropy-rate result under path mergeability. The result here
assumes finite observable Hankel rank and controls both whole exterior
blocks simultaneously. It concerns stationary classical outputs, not
quantum conditional mutual information for quantum systems, and not
forgetting of hidden-state labels. For measured matrix-product-state
comparisons, see Y. Aragonés-Soria, J. Åberg, C.-Y. Park and M. J.
Kastoryano, \href{https://arxiv.org/abs/2010.11643}{arXiv:2010.11643}.

AI tools used: ChatGPT

\end{document}